\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Coordinate Boxes Uniquely Maximize the Isotropic Constant Among Unconditional Bodies with Long Sections and Small or Rare Excess},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\tr}{tr}

\title[Long coordinate sections and random intersection entropy]{Coordinate Boxes Uniquely Maximize the Isotropic Constant Among Unconditional Bodies with Long Sections and Small or Rare Excess}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25695673}{December 27, 2026, 19:35 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/HKJLP.QKRGW}{mathpreprints.org/HKJLP.QKRGW}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove the sharp cube bound $1/\sqrt{12}$ on the isotropic constant for
unconditional convex bodies whose nonempty coordinate sections
all contain $[-1,1]$, provided each coordinate
has absolute value at most $17/16$ or exceeds one in absolute value with
probability at most $1/33$ under the uniform law on the body, with the
choice allowed to vary by coordinate. Equality holds
precisely for coordinate boxes. This result requires no bound on dimension
or on the fraction of a surrounding box that is retained; the proof uses a relative entropy
contraction for indicators of central intervals.
For origin-symmetric convex bodies contained in an axis-aligned cube with a
small missing volume fraction,
we also prove a logarithmically weighted estimate for the effect
of intersecting opposite translates by a random midpoint. It
holds separately for the entropy of the normalized sum and the
mean log determinant of the conditional covariance of the
difference, and yields strict comparison outside coordinate boxes when
short sections carry a sufficiently small share of the squared deviation.
For cross-polytopes in high dimension the normalized sum has less
entropy than for the cube, while the combined gap stays positive.
For a family with two coupled blocks in even dimension $n$, the two
terms, centered at the cube values with entropy doubled, both
grow as $\log\log n+O(1)$. Neither the symmetric cube conjecture nor the
random intersection comparison is settled in general.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/HKJLP.QKRGW}{mathpreprints.org/HKJLP.QKRGW} and \href{https://github.com/david44hello/paper_long_coordinate_sections_cube_slicing/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-27, 19:35 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25695673}{doi:10.5281/zenodo.25695673} (latest \href{https://doi.org/10.5281/zenodo.25695672}{25695672}) \textperiodcentered{} \href{https://github.com/david44hello/paper_long_coordinate_sections_cube_slicing/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_long_coordinate_sections_cube_slicing/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
\begin{itemize}
\item Theorem~\ref{thm:flags} gives a new case of the symmetric
cube conjecture~\cite[Conjecture~1]{FMS}. It permits a different
choice of the two tests in each coordinate. In particular, for
an unconditional body inside the cube $[-1,1]^n$, it suffices
that every nonempty coordinate section have length at least
$16/17$ of the side of the cube.
\item Theorem~\ref{thm:gains} controls two entropy comparisons
by the widths and centers of coordinate sections. It gives a
strict random intersection comparison outside coordinate boxes
for a sufficiently small
missing fraction when all nonempty sections are sufficiently long, with
absolute thresholds. Here only simultaneous sign symmetry is
needed. Short sections may account for a sufficiently small
share of the total squared deviation.
\item Proposition~\ref{prop:cross} shows that the comparison for
the entropy of the normalized sum fails in high dimension on
cross-polytopes, even though the combined comparison holds there
in high dimension. Theorem~\ref{thm:blocks} shows why the
logarithmic lower bound needs a volume hypothesis.
\end{itemize}

The cube conjecture asks whether the isotropic constant
$L_K=(\det\Cov U_K)^{1/(2n)}/|K|^{1/n}$ of every origin-symmetric
convex body is at most $1/\sqrt{12}$. For a uniform point in
an axis-aligned cube, conditioning on all but one coordinate leaves a fixed
uniform interval. For other bodies we compare the gain from
variability of these intervals with the cost of this variability
in the covariance determinant. In the first part we observe
which coordinates lie in a central interval and vary its size.
In the second part we observe sums of two independent points.

In earlier work~\cite{Goel2026TV}, we proved the sharp local slicing and
entropy inequality for a single even log-concave law within a
dimension-free total variation neighborhood of the uniform laws on
centered parallelepipeds. The companion paper~\cite{Goel2026RI}
(version~2) establishes a sharp local form of the random intersection
comparison near parallelepipeds in each fixed dimension, treats sparse
convex constraints of bounded coordinate size and incidence, and gives a
polynomial range in the dimension for unconditional bodies with axis
contacts. Here, Theorem~\ref{thm:flags} proves the sharp symmetric cube
bound for unconditional bodies with long coordinate sections without
requiring total variation proximity, bounded incidence, or any lower
bound on the retained volume fraction. For the second part, we recall
the orthogonal polynomial calculation from~\cite[Section~8]{Goel2026RI}
and adapt the conditional interval argument
of~\cite[Section~10]{Goel2026RI} to moving centers. Our estimate uses a
range of scales and controls the two entropy quantities separately,
complemented by the cross-polytope and coupled-block examples. All
needed formulas are derived in full here, and neither of the global
conjectures about the cube and random intersections is assumed or
settled.

\section{Coordinate sections and two entropy comparisons}\label{sec:common}

A convex body in $\R^n$ is compact, convex and has nonempty interior.
Fix $n\ge2$. Let $X,Y$ be independent with the uniform law $U_K$
of a convex body $K$, and set $\Sigma=\Cov X$. Use natural
logarithms, and write $h$ for differential entropy. Set
\[
 G(K)=2\log|K|-n\log12-\log\det\Sigma,\quad
 s=(X+Y)/2,\qquad t=(X-Y)/2.
\]
For $K=-K$ the gap in the random intersection comparison is
\[
 \mathcal D(K)=2G(K)-\E G\big((K-s)\cap(K+s)\big).
\]
Given $s$, the conditional law of $t$ is uniform on this
intersection, of positive volume almost surely. Put
$S=\sqrt2\,\Sigma^{-1/2}s$, $T'=\sqrt2\,\Sigma^{-1/2}t$.
We separate two terms of the gap by writing
\begin{align}
 A_*(K)&=2h(S)-n(1+\log 6)=2h(s)-n-\log\det(3\Sigma),\label{eq:astar}\\
 B_*(K)&=\E\log\det\Cov(T'\mid S)+n(1-\log2)
     =n-\log\det\Sigma+\E\log\det\Cov(t\mid s).\label{eq:bstar}
\end{align}
Both are invariant under invertible linear maps and vanish on
centered parallelepipeds, as is
seen by integrating the triangular midpoint density for a uniform
interval. The change of variables gives
$h(s)+h(t\mid s)=2\log |K|-n\log 2$, whence
$\mathcal D(K)=A_*(K)+B_*(K)$. The terms are finite by the bounded
compactly supported midpoint density and the boundedness of $G$
in each dimension by ellipsoid normalization.

Given the other coordinates $X_{\hat i}$, the section in coordinate
$i$ is an interval $[C_i-B_i,C_i+B_i]$ with center $C_i$ and
half-length $B_i$. We view both as functions of the base
$X_{\hat i}$ or of $X$ and set $m_i=\E B_i$. For the estimates
near the cube $Q=[-1,1]^n$, assume $K=-K\subseteq Q$ and write
\[
 p=1-|K|/2^n,\quad d=1-p,\quad W_i=(B_i-m_i)^2+C_i^2,
\]
\[
 v_i=\E W_i,\quad V=\sum_i v_i,\quad
 \mathcal L=\sum_i\E[W_i\log(\mathrm e/W_i)] .
\]
Use $0\log 0=0$ and interpret $W_i\log(\mathrm e/W_i)$
as zero at $W_i=0$. The condition of unconditionality means
invariance under every coordinate sign change. It gives $C_i=0$.
A centered coordinate box is a product $\prod_{i=1}^n[-a_i,a_i]$
with $a_i>0$; in the unconditional setting, every coordinate box
is centered.
In the next section the inner and outer intervals are normalized
separately from this small-loss setting.

\section{Long sections with no restriction on volume loss}\label{sec:cores}

We observe which coordinates lie in a shrinking or expanding
central interval. An entropy comparison for these observations gives a
lower bound for the dual total correlation
\[
       D_*(X)=h(X)-\sum_i h(X_i\mid X_{\hat i}).
\]
Convexity controls how much the observations can tell us about
the section lengths. Together the two estimates give a logarithmic
gain when the inner and outer intervals are close.

\begin{theorem}\label{thm:cores}
Let $K$ be a convex body. Suppose each nonempty coordinate section
contains $[-1,1]$ and is contained in $[-1-\eta,1+\eta]$, where
$0<\eta\le1$. Put
\[
        \gamma(\eta)=\frac{\log(1+1/\eta)-1/(1+\eta)}{1+\eta}.
\]
For $X$ uniform on $K$ we have
\begin{align}
 2D_*(X)&\ge \gamma(\eta)\sum_i\Var B_i,\label{eq:coresinfo}\\
 G(K)&\ge(\gamma(\eta)-2)\sum_i\Var B_i
                             -3\sum_i\Var C_i.\label{eq:coresgap}
\end{align}
In particular, if $K$ is unconditional and $\eta\le1/21$, then
$G(K)\ge0$, with equality precisely for coordinate boxes.
\end{theorem}

By separate coordinate scalings, the last statement applies to
unconditional bodies in $[-1,1]^n$ whose nonempty coordinate
sections have half-length at least $21/22$. It suffices to check
the section inclusions almost everywhere on the respective
projections. Indeed, the valid bases are then dense in each
projection, so the inner inclusion extends by closedness. Any
violation of an outer bound would occur also on an open set of
interior points by convexity. There is no symmetry requirement in
\eqref{eq:coresinfo} or \eqref{eq:coresgap}.

\subsection*{The conditional law of the excesses}

Call $[-1,1]$ the core. Any coordinate of any point of $K$ can
be replaced by any value in the core, keeping the point in $K$.
Set
\[
 Z_j=\operatorname{sign}(X_j)(|X_j|-1)_+,\qquad I_j=\mathbf1_{\{Z_j=0\}} .
\]
Thus $Z_j$ records only the signed excess outside the core.
Changing core positions in the base of a section leaves that
section unchanged, by applying the replacement property in both
directions. Hence $B_i,C_i$ are functions of $Z_{\hat i}$.
Given $Z$, the positions with $I_j=1$ are independent uniforms
on the core, by integration on each pattern of core indices.

For $0\le u<1$ put $Y_j^u=\mathbf1_{\{|X_j|\le u\}}$.
Fix a set $J$ of indices to observe, and condition on $Y_J^u$,
with $A\subseteq J$ the indices where the observation is one.
We show that in the conditional law, for arbitrary real $a_j$,
\begin{equation}\label{eq:corescov}
       \Var\Big(\sum_{j\notin A}a_j I_j\Big)
                        \le\sum_{j\notin A} a_j^2\E I_j .
\end{equation}

If $A$ is the whole set of coordinates there is nothing to show.
Otherwise set the coordinates of $A$ to zero and call the
resulting slice in the remaining coordinates $H$. Put
\[
    L=\{z:z+[-1,1]^{A^c}\subseteq H\},\qquad
    H(r)=L+\prod_{j\notin A}[-r_j,r_j]\quad(r_j>0).
\]
The set $L$ is compact and convex and contains zero. It is closed
under setting any coordinate to zero by the replacement property
of $H$, hence also under contracting any coordinate towards zero.
We have $H=H(\mathbf1)$. Indeed, for each $x\in H$ the translate
of the core box by its signed excess vector is in $H$. In each
coordinate this translate uses only the interval spanned by $x_j$
and the core, and successive changes in these intervals are
allowed by replacement and convexity. This proves that the excess
vector belongs to $L$. The reverse inclusion follows by definition.

For general $r$, membership in $H(r)$ is equivalent to the signed
excess vector relative to the intervals $[-r_j,r_j]$ belonging
to $L$. For if $x=z+y$ with $z\in L$ and $|y_j|\le r_j$, the
excess vector is a coordinatewise contraction of $z$. The converse
follows by subtracting the excess vector from $x$.

Consequently the volume $|H(r)|$ is a sum of nonnegative terms
indexed by sets $D\subseteq A^c$ of coordinates in their cores.
The term for $D$ is a constant times $\prod_{j\in D}r_j$, since
the integral in the other excesses is independent of $r$. With
$r_j=1-u$ on $J\setminus A$ and $r_j=1$ elsewhere, the terms
divided by their sum give exactly the conditional probabilities
of the patterns of $(I_j)_{j\notin A}$. In fact each core in
$J\setminus A$ retains length $2(1-u)$, while the coordinates
of $A$ supply a common factor $(2u)^{|A|}$ before normalization.
We consider only observations of positive probability.

The function $\log |H(r)|$ is concave by Brunn--Minkowski, since
Minkowski interpolation gives the body with interpolated $r$.
Along $r_j(1+v a_j)$ the second derivative at $v=0$ is the
variance in \eqref{eq:corescov} minus its right side, by
differentiating the products above. This proves the estimate.

\subsection*{How much variation remains}

For any bounded real function $F$ of $Z$, set
$v(u)=\E\Var(F\mid Y_J^u)$. We claim
\begin{equation}\label{eq:coresretain}
                      v(u)\ge (1-u)\Var F .
\end{equation}
For $0<u<u+\epsilon<1$ the earlier observations give no further
information about $Z$ given the later ones. Indeed the positions
with later flag one, even given $Z$, are independent uniforms
on $[-u-\epsilon,u+\epsilon]$. Thus $v(u)-v(u+\epsilon)$ is the
expected squared change of the conditional mean.

In a given state at $u$, use $\E_u,\Cov_u,\Var_u$ for conditional
moments and put $p_j=\E_u I_j$. For $j\in J\setminus A$ the flag
changes with probability $p_j\epsilon/(1-u)$. Given this change
alone, the conditional mean of $F$ changes by
$\Cov_u(F,I_j)/p_j$, since the change weights the law of $Z$
proportionally to $I_j$. Terms with $p_j=0$ are omitted.
Two or more changes have probability $O(\epsilon^2)$ by independence
of core positions given $Z$ and the present state. Requiring no
other changes therefore modifies the new mean by $O(\epsilon)$
when $p_j>0$. If no flag changes, the mean changes by $O(\epsilon)$.
Here the state, dimension, $F$ and $u$ are fixed. Hence
\[
 -v'(u)=\frac1{1-u}\E\sum_{j\in J\setminus A}
                     \frac{\Cov_u(F,I_j)^2}{p_j}
                \le\frac{v(u)}{1-u}.
\]
For the inequality, pair $F$ with the linear combination in
\eqref{eq:corescov} and use Cauchy--Schwarz and duality.
The state probabilities and unnormalized moments are polynomials
in $u$ by conditioning on $Z$. Each state has positive probability
for $0<u<1$ since $K$ contains the core box. Thus $v$ is
differentiable there and continuous at zero by boundedness of $F$.
Now $v(u)/(1-u)$ is nondecreasing and $v(0)=\Var F$, proving
\eqref{eq:coresretain}.

\subsection*{Entropy of the flags}

\begin{proof}[Proof of Theorem~\ref{thm:cores}]
Write $H$ for discrete entropy and put
\[
     R(u)=H(Y^u)-\sum_i H(Y_i^u\mid X_{\hat i}).
\]
As the flags are deterministic coordinate functions,
\[
 D_*(X)-R(u)=h(X\mid Y^u)-\sum_i h(X_i\mid X_{\hat i},Y^u)\ge0
\]
by the entropy chain rule and monotonicity under conditioning.
All entropies here are finite since $X$ and its marginals have
bounded densities and compact support and the flags take finitely
many values.

Allow separate thresholds and differentiate in the threshold
of coordinate $i$ at their common value $u\in(0,1)$. Given
$X_{\hat i}$ the flag is one with probability $ub_i$, where
$b_i=1/B_i$. Given the other flags it is one with probability
$u\bar b_i$, where $\bar b_i=\E[b_i\mid Y_{\hat i}^u]$.
In $H(Y^u)$ only the conditional entropy of this flag given the
others needs differentiation. For a binary probability $ub$ the
entropy derivative is $b(\log(1/b-u)-\log u)$. Summing the partial
derivatives gives
\[
    R'(u)=\sum_i\E\left[\bar b_i\left(
       \log(\E_{*,i}B_i-u)-\E_{*,i}\log(B_i-u)\right)\right],
\]
where $\E_{*,i}$ weights the conditional law given $Y_{\hat i}^u$
by $b_i/\bar b_i$, so $\E_{*,i}B_i=1/\bar b_i$. Differentiation
is justified on compact subintervals of $(0,1)$ by the finite
flag formula and $1\le B_i\le1+\eta$.

The logarithmic gap is at least
$\Var_{*,i} B_i/(2(1+\eta-u)^2)$ by the second derivative bound.
By minimizing the squared error over constants and using
$b_i\ge1/(1+\eta)$ we have
\[
     \bar b_i\Var_{*,i} B_i\ge
               \frac{\Var(B_i\mid Y_{\hat i}^u)}{1+\eta}.
\]
Apply \eqref{eq:coresretain} to $B_i$ with $J$ excluding $i$.
Since $R(0)=0$ and $R$ is continuous at zero, integration gives
\eqref{eq:coresinfo} using
\[
 \int_0^1\frac{1-u}{(1+\eta-u)^2}\,du
                  =\log(1+1/\eta)-\frac1{1+\eta}.
\]

Finally $h(X_i\mid X_{\hat i})=\E\log(2B_i)$ and
$\Var X_i=\E B_i^2/3+\Var C_i$. By Hadamard's inequality,
\[
 G(K)\ge 2D_*(X)-\sum_i\left(
              \log(\E B_i^2+3\Var C_i)-2\E\log B_i\right).
\]
The tangent bound at $m_i^2$ gives an upper bound for the first
logarithm of $2\log m_i+\Var B_i+3\Var C_i$, since $m_i\ge1$.
Taylor's inequality gives $2\E\log B_i\ge2\log m_i-\Var B_i$.
This proves \eqref{eq:coresgap}. For $\eta\le1/21$ we have
$\gamma(\eta)\ge\gamma(1/21)>2$ by the integral formula and
$\log 22>3.08$. Under unconditionality $C_i=0$ for every $i$.
Equality in $G(K)\ge0$ thus forces all $B_i$ to be constant
almost surely. Each conditional coordinate law is then a fixed
centered uniform law, so the joint law is a product. Its closed
support is a coordinate box. Conversely all such boxes have $G=0$.
\end{proof}

\section{A criterion using the mass outside each core}\label{sec:flags}

We now use relative entropy in place of the variance estimate
\eqref{eq:coresretain}. The resulting criterion permits the body
to extend far beyond the core box.

\begin{theorem}\label{thm:flags}
Let $K$ be an unconditional convex body with every nonempty
coordinate section containing $[-1,1]$. Suppose that in each
coordinate $i$ at least one of the following conditions holds
for $X$ uniform on $K$.
\begin{equation}\label{eq:flagtests}
              |X_i|\le 17/16\ \text{almost surely},
          \qquad \Pr(|X_i|>1)\le 1/33 .
\end{equation}
The choice may depend on $i$. Then $G(K)\ge0$, with equality
precisely for coordinate boxes.
\end{theorem}

For example, take
\[
             K=\left\{x:\sum_i (|x_i|-1)_+\le n/4096\right\}.
\]
Each coordinate reaches $1+n/4096$. In the positive orthant the
part with exactly $j$ coordinates exceeding one has volume
$w_j=\binom nj(n/4096)^j/j!$ by the simplex volume. Since
$j^2w_j=(n-j+1)(n/4096)w_{j-1}$ for $1\le j\le n$, the second
moment of the count is at most $n^2/4096$. By Cauchy--Schwarz
and permutation symmetry each coordinate therefore exceeds one
in absolute value with probability at most $1/64$.

\subsection*{Relative entropy of the flags}

Use the construction of Section~\ref{sec:cores} without any
symmetry assumption. Allow arbitrary positive core half-lengths
$r_j$ (with cores $[-r_j,r_j]$) by coordinate scaling, so the signed excess is
$Z_j=\operatorname{sign}(X_j)(|X_j|-r_j)_+$ (writing $Z=(Z_j)_{j=1}^n$) and the flag at
$0\le u<1$ is $Y_j^u=\mathbf1_{\{|X_j|\le u r_j\}}$, with
$Y_J^u=(Y_j^u)_{j\in J}$. Write
$D_{\rm KL}(\rho\Vert\nu)=\int\log(d\rho/d\nu)\,d\rho$ for
relative entropy (Kullback--Leibler divergence).

\begin{lemma}\label{lem:flags}
Let $\nu$ be the law of $Z$ and let $\rho$ have a density relative
to $\nu$ bounded above and away from zero. Under either law,
given $Z$, sample the core positions independently and uniformly
in their cores. For an index set $J$ let $\rho^u,\nu^u$ be the
respective laws of $Y_J^u$. Then
\begin{equation}\label{eq:flagKL}
         D_{\rm KL}(\rho^u\Vert\nu^u)\le u D_{\rm KL}(\rho\Vert\nu).
\end{equation}
\end{lemma}
\begin{proof}
Fix the observed flags and let $\rho_0,\nu_0$ denote the two
conditional laws of $Z$. For indices $j\in J$ with flag zero
write $p_j,q_j$ for the respective conditional probabilities
of $I_j=1$, where $I_j=\mathbf1_{\{Z_j=0\}}$. In this proof sums
and products over $j$ use these indices. By the volume formula of
Section~\ref{sec:cores}, for $z_j>0$ the expectation
$\E_{\nu_0}\prod_j z_j^{I_j}$ is the volume ratio from multiplying
the remaining core lengths in those coordinates by $z_j$.
Its logarithm is concave by Brunn--Minkowski and therefore bounded
above by its tangent $\sum_j q_j(z_j-1)$ at the all-ones vector.
Changing measure to $\rho_0$ and using Jensen's inequality gives
\[
 D_{\rm KL}(\rho_0\Vert\nu_0)\ge
             \sum_j(p_j\log z_j-q_j(z_j-1)).
\]
Take $z_j=p_j/q_j$, omitting null terms.

Put $A(u)=D_{\rm KL}(\rho^u\Vert\nu^u)$. Under either law, given
the flags at $u+h$ for $0<u<u+h<1$, the flags at $u$ are obtained
by independently retaining each one with probability $u/(u+h)$.
Thus by the chain rule $A(u+h)-A(u)$ is the mean under $\rho^u$
of the conditional divergence of the later flags given the earlier
ones. For a single change at $j$ the two probabilities are
$hp_j/(1-u)+O(h^2)$ and $hq_j/(1-u)+O(h^2)$ by independence
of core positions given $Z$. Multiple changes contribute $O(h^2)$
by bounded likelihood ratios. The no-change term contributes
$h\sum_j(q_j-p_j)/(1-u)+O(h^2)$ by expanding the logarithm.
Consequently,
\begin{align*}
 A'(u)&=\frac1{1-u}\E_{\rho^u}
          \sum_j\left(p_j\log(p_j/q_j)-p_j+q_j\right)\\
      &\le\frac{\E_{\rho^u} D_{\rm KL}(\rho_0\Vert\nu_0)}{1-u}
       =\frac{D_{\rm KL}(\rho\Vert\nu)-A(u)}{1-u}.
\end{align*}
The last equality uses the common conditional law of the flags
given $Z$. The flag probabilities are polynomials, positive for
$0<u<1$, with $A(0)=0$ by continuity. Integration proves
\eqref{eq:flagKL}.
\end{proof}

\subsection*{Widths on the uniform projections}

Return to core half-lengths one. Let $U_i$ denote expectation
under uniform probability on the projection omitting coordinate
$i$, and put $M_i=U_i B_i$. This differs in general from the
mean $m_i$ under the actual base law, whose density relative to
uniform probability on the projection is $B_i/M_i$. Define
\[
        L_1(x)=\int_0^1(1-u)\log(x-u)\,du\qquad(x\ge1).
\]
We claim
\begin{equation}\label{eq:flagwidths}
           D_*(X)\ge\sum_i\frac{L_1(M_i)-U_i L_1(B_i)}{M_i}.
\end{equation}

Fix $i$ and write $B=B_i$, $M=M_i$. In the formula for $R'(u)$
in the proof of Theorem~\ref{thm:cores} (where $B_i\ge 1$ is bounded by
compactness of $K$, which suffices to justify the threshold derivative),
the $i$-th summand is
\[
       \frac1M U_i\left[\log\big(U_i[B\mid Y_{\hat i}^u]-u\big)
                                      -\log(B-u)\right],
\]
since weighting the actual base by $1/B$ gives the uniform
projection divided by $M$. Take $\rho$ to be the law of the
base excesses under this uniform projection, and $\nu$ its
tilt by $(B-u)/(M-u)$, a function of those excesses.

To apply Lemma~\ref{lem:flags} separately at each fixed $u$ after
differentiating $R$, shorten just the
$i$-th core to half-length $1-u$. In the notation of
Section~\ref{sec:cores} use $H=K$, $A=\varnothing$ and the body
$H(r)$ with $r_i=1-u$, $r_j=1$ for $j\ne i$. Each interval
in coordinate $i$ shrinks by $u$ at both ends because its two
excesses are unchanged. Thus the projection is unchanged and
the uniform law on this new body gives precisely $\nu$ on the
base excesses. Extend $\nu$ to all excesses by this law and
extend $\rho$ by the same conditional distribution of $Z_i$.
This preserves their divergence. The channel to $Y_{\hat i}^u$
is exactly the one in the lemma with $J$ omitting $i$ and
the likelihood ratios are bounded in both directions for $u<1$.
The displayed summand consequently equals
\[
 \frac{D_{\rm KL}(\rho\Vert\nu)-D_{\rm KL}(\rho^u\Vert\nu^u)}{M}
      \ge \frac{1-u}{M}\left(\log(M-u)-U_i\log(B-u)\right).
\]
Here the density of $\nu^u$ relative to $\rho^u$ is the conditional
average of the tilt given the other flags. Integrating proves
\eqref{eq:flagwidths}. Up to this point no symmetry was needed.

\subsection*{A scalar comparison}

\begin{proof}[Proof of Theorem~\ref{thm:flags}]
Under unconditionality $C_i=0$. Put $\Phi(x)=x\log x-L_1(x)$,
so that direct differentiation gives
\[
                    \Phi''(x)=\log\frac{x}{x-1}\qquad(x>1).
\]
By \eqref{eq:flagwidths} and the last entropy calculation in
Section~\ref{sec:cores}, $G(K)$ is bounded below by the sum over
$i$ of
\begin{align*}
 &\frac2M\big(L_1(M)-U_i L_1(B)+U_i(B\log B)\big)
                                    -\log\frac{U_i B^3}{M}\\
 &\hspace{25mm}
       =\frac2M\big(U_i\Phi(B)-\Phi(M)\big)-\log\frac{U_iB^3}{M^3}.
\end{align*}
This vanishes when $B$ is constant. Otherwise set
$\sigma^2=U_i(B-M)^2>0$, $a=M-1>0$ and $k=U_i(B-M)^3/\sigma^2$.
Taylor's integral formula and convexity of $\Phi''$ give
\[
   2\big(U_i\Phi(B)-\Phi(M)\big)\ge
                \sigma^2\log\left(1+\frac1{a+k/3}\right).
\]
Indeed, weight the projection law by $(B-M)^2/\sigma^2$ and
independently take $v$ with density $2(1-v)$ on $[0,1]$.
The argument $M+v(B-M)$ of $\Phi''$ then has mean $M+k/3>1$.
The integral formula extends to $B=1$ by continuity, since the
logarithmic singularity is integrable. As
$U_iB^3=M^3+(3M+k)\sigma^2$, it suffices by $\log x\le x-1$
to prove
\begin{equation}\label{eq:flagscalar}
         \log(1+1/(a+k/3))-\frac{3M+k}{M^2}>0 .
\end{equation}

If $B\le1+\eta$ with $\eta=1/16$, then $k\le\eta-a$.
The left side of \eqref{eq:flagscalar} is at least
\[
        \log(1+3/(\eta+2a))-\frac{3+2a+\eta}{(1+a)^2}.
\]
This decreases on $[0,\eta]$ since the first term has derivative
$-6/((\eta+2a)(3+\eta+2a))$ and the derivative of the subtracted
term has magnitude at most $4+4\eta$. The value at $a=\eta$
is $\log 17-48/17>0$.

In the second case of \eqref{eq:flagtests},
$\Pr(|X_i|>1)=a/(1+a)$, so $a\le1/32$. We show $k\le2\sigma\le2a$.
Under the uniform projection, $B-1$ has log-concave survival
function $S_0$ by concavity of $B$ and Brunn--Minkowski.
It is positive almost surely since a nonnegative concave function
positive somewhere is positive throughout the interior.
Hence $S_0(x+y)\le S_0(x)S_0(y)$ for $x,y\ge0$ by log-concavity
and $S_0(0)=1$. Integration on the positive quadrant gives
$U_i(B-1)^2\le2a^2$, so $\sigma\le a$.

Compare $B-1$ with $a-\sigma+\sigma E$ for a unit mean exponential
variable $E$. The latter is nonnegative and has the same first two
moments. The difference of survivals, original minus comparator,
is nonpositive up to $a-\sigma$ and positive only on an interval
thereafter, since the second log survival is then affine.
This interval is bounded by compactness of the projection and
boundedness of $B$. If the difference is not zero almost everywhere,
it must be positive somewhere by equality of means. Multiply it by
the monic quadratic with roots at the ends of the positive interval.
The product integrates to a nonpositive value, and the constant and
linear terms integrate to zero by the matching moments. Thus the
third moment, and also the third centered moment, cannot exceed
the comparator's. This proves $k\le2\sigma$. Consequently
\[
 \log(1+1/(a+k/3))\ge\log(1+3/(5a))\ge\log(101/5)>3,\qquad
               \frac{3M+k}{M^2}\le\frac{3+5a}{(1+a)^2}\le3.
\]
This finishes \eqref{eq:flagscalar}. Equality requires all widths
constant on their projections almost everywhere, giving exactly
the boxes as in Theorem~\ref{thm:cores}.
\end{proof}

\section{A reference estimate for a sum}\label{sec:operator}

For independent uniform points $x,y$ in the cube $Q$ write $\mu$
for the uniform law and $\pi$ for the law of $(x+y)/2$.
Let $Tf$ be the conditional expectation of $f(x)$ given this
midpoint. We use the following consequence of the polynomial
diagonalization in \cite[Section~8]{Goel2026RI}. For all $f\in L^2(\mu)$
orthogonal to the constant and the coordinate functions,
\begin{equation}\label{eq:gap}
             \|Tf\|_{L^2(\pi)}^2\le \tfrac14\|f\|_{L^2(\mu)}^2.
\end{equation}
Here we recall the proof. In one coordinate rescale to the
unit interval and condition on the sum, whose density at $s$
is $\min(s,2-s)$ for $0<s<2$. Thus $T^*T$ has kernel
\[
             -\log\max(u,v)-\log(1-\min(u,v)),
\]
by integrating the reciprocal density over the common sums
between $\max(u,v)$ and $1+\min(u,v)$. For a polynomial $f$
put $h=T^*Tf$. Differentiating gives
$u(1-u)h'(u)=u\int_0^1 f-\int_0^u f$.
Hence $h$ is a polynomial of degree at most $\deg f$.
For a polynomial of degree $j\ge1$ its leading coefficient
is that of $f$ divided by $j(j+1)$. By self-adjointness the
orthogonal polynomials are eigenvectors with these eigenvalues
and the constant has eigenvalue one. For a product of coordinates
take products of these polynomials, which are complete by
polynomial density. After omitting degrees zero and one in total,
the product of eigenvalues is at most $1/4$, attained by two
linear factors when $n\ge2$. This proves \eqref{eq:gap}.

\section{Conditional variation of section endpoints}\label{sec:scales}

Return to an origin-symmetric convex body $K\subseteq Q=[-1,1]^n$.
We estimate how much of the variation of a section endpoint remains
after conditioning on the other midpoint coordinates. Both endpoints
are needed since the centers may move. In this section $c,C$ denote
absolute positive constants which may change from line to line.

Let $w_i=s_{\hat i}$ and define
\[
      F_i^\pm=B_i-m_i\pm C_i,\qquad
      N_i=N_i(\lambda)=\{W_i(X)\le\lambda^2,\ W_i(Y)\le\lambda^2\}.
\]
Thus $F_i^+$ is the centered upper endpoint and $F_i^-$ is the
centered negative lower endpoint. Both are concave on $K$.
Define
\[
 D_i^\pm(\lambda)=
 \E\left[\Pr(N_i\mid w_i)
          \Var\big(F_i^\pm(X)+F_i^\pm(Y)\mid w_i,N_i\big)\right],
\]
using zero when the conditional probability vanishes.

\begin{theorem}\label{thm:scales}
There are absolute constants $c_0,c,C>0$ such that if
$K=-K\subseteq Q$ and $p\le c_0$, then
\begin{equation}\label{eq:scales}
        \sum_{i,\pm}\int_0^{1/64}D_i^\pm(\lambda)\,
                     \frac{d\lambda}{\lambda}
                         \ge c\mathcal L-CV .
\end{equation}
\end{theorem}

\subsection*{Conditional variance with an exceptional set}

For a real function $H$ on $K$ write
\[
      U(H)=|\E H(X)|^2+\sum_j|\E[H(X)X_j]|^2.
\]
These terms account for the constant and linear functions, whose
sums over $X,Y$ are determined by $s$.

\begin{lemma}\label{lem:robust}
Suppose $|H|\le M$ and $H$ agrees with a concave function on $K$
except on a set of $U_K$-probability $q$. For all sufficiently
small $p$, with absolute constants,
\begin{equation}\label{eq:robust}
  \E\Var(H(X)+H(Y)\mid s)\ge c\E[H(X)^2]-CU(H)-CM^2q .
\end{equation}
\end{lemma}
\begin{proof}
We first give a scalar estimate. Suppose that $A,B$ are exchangeable,
bounded in magnitude by $M$, and the survival function
$x\mapsto\Pr(A\ge x)$ is uniformly within $\epsilon$ of a
log-concave survival function. Put $a=\E(A+B)$. Then
\begin{equation}\label{eq:twoclusters}
  10^{-5}a^2\le
    \Var(A+B)+\E\min(A^2,B^2)+M^2\epsilon .
\end{equation}
This is immediate if $\epsilon\ge .01$ or $a=0$. Otherwise, if
the inequality failed, with probability at least $.99$ we would have
\[
       |A+B-a|\le .04|a|,\qquad \min(|A|,|B|)\le .04|a|
\]
by Markov's inequality on the sum of squares. Thus one member of
the pair is within $.08|a|$ of zero and the other within $.08|a|$
of $a$. By exchangeability $A$ lies in each of these disjoint
intervals with probability at least $.495$. At the points
$\min(0,a)-.1|a|$ and $\max(0,a)-.1|a|$ the approximating survival
function is therefore at least $.98$ and $.485$, respectively, but
at their midpoint it is at most $.515$. This contradicts log-concavity.

Now put $v=\E[H(X)^2]$, $k=\mathbf1_K$ and $h_0=kH$ extended by
zero. For independent uniform cube points $x,y$, write $\pi$ for
the reference law of $(x+y)/2$ and use the reference operator
$Tf(s)=\E[f(x)\mid (x+y)/2=s]$. Put
\[
    R(s)=\E[k(x)k(y)\mid (x+y)/2=s],\qquad
    \mathcal B=\{s:R(s)<.95\}.
\]
Separating the constant and the normalized linear coordinates
$\sqrt3 x_j$ in \eqref{eq:gap} gives
\[
              \|Th_0\|_{L^2(\pi)}^2\le dv/4+3U(H).
\]
Indeed the squared norm of $h_0$ on the cube is $dv$, and the
squared norm of its projection on constants and linear functions
is at most $3d^2U(H)$. The images of this subspace and its
orthogonal complement are orthogonal by the polynomial expansion.

Let $a(s)=\E[H(X)+H(Y)\mid s]$. By exchangeability,
$R(s)a(s)/2$ is the reference conditional expectation of
$h_0(x)k(y)$ given $(x+y)/2=s$. Replacing $k(y)$ by one costs
at most $\sqrt{dvp}$ in $L^2(\pi)$ by Jensen and independence.
The actual midpoint law has density $R/d^2$ relative to $\pi$.
It follows for $p$ sufficiently small that
\[
 \E[\mathbf1_{\mathcal B^c}a(s)^2]
 \le\frac{4}{.95d^2}
          \left(\sqrt{dv/4+3U(H)}+\sqrt{dvp}\right)^2
 \le 1.3v+CU(H).
\]

Given $s$, the law of $X$ is uniform on $K\cap(2s-K)$. By
Brunn--Minkowski on superlevel sets, the concave representative
has log-concave survival function under this law. Its difference
from the survival function of $H(X)$ is bounded by the conditional
exceptional probability, whose mean is $q$. Use
\eqref{eq:twoclusters} given $s$ in $\mathcal B$. The integral
there of the minimum term is at most
\[
        \E[\mathbf1_{\mathcal B}|H(X)H(Y)|]
                    \le\Pr(s\in\mathcal B)^{1/2}v
\]
by Cauchy--Schwarz and independence. Thus with $D$ the left
side of \eqref{eq:robust},
\[
  2v\le D+\E a(s)^2
     \le D+1.3v+CU(H)
        +10^5\big(D+\Pr(s\in\mathcal B)^{1/2}v+M^2q\big).
\]
Since $\int (1-R)\,d\pi=1-d^2$, the actual probability of
$\mathcal B$ is at most $(1-d^2)/(.05d^2)$. Taking $p$
sufficiently small proves the lemma.
\end{proof}

\subsection*{Truncation of the endpoints}

Set $\lambda_0=1/64$. For $0<\lambda\le\lambda_0$ write
\[
    L_i=\{W_i\le\lambda^2\},\qquad
    q_i(\lambda)=\Pr(L_i^c),\qquad
    Z_i^\pm=F_i^\pm\mathbf1_{L_i}.
\]
Then $|Z_i^\pm|\le2\lambda$ and Lemma~\ref{lem:robust} gives
\begin{equation}\label{eq:truncation}
   D_i^\pm(\lambda)\ge c\E[(Z_i^\pm)^2]
                  -CU(Z_i^\pm)-C\lambda^2q_i(\lambda).
\end{equation}
Indeed conditioning on $w_i$ instead of $s$ increases the
mean conditional variance of the truncated sum. Predict that
sum by its mean given $w_i,N_i$, taking zero when $N_i$ has
zero conditional probability. On $N_i$ the integrated squared
error is $D_i^\pm(\lambda)$, while on $N_i^c$ the pointwise
squared error is at most $64\lambda^2$. Now use
$\Pr(N_i^c)\le2q_i(\lambda)$ and optimality of the conditional
mean given $w_i$.

The sum of the two squares $(Z_i^\pm)^2$ is
$2W_i\mathbf1_{L_i}$. By integration in $\lambda$,
\begin{align*}
 \int_0^{\lambda_0}\lambda^2q_i(\lambda)\,\frac{d\lambda}{\lambda}
     &\le v_i/2,\\
 \int_0^{\lambda_0}\E[W_i\mathbf1_{L_i}]\,\frac{d\lambda}{\lambda}
     &=\E\big[W_i\log_+(\lambda_0/\sqrt{W_i})\big]\\
     &\ge\tfrac12\E[W_i\log(\mathrm e/W_i)]-C v_i .
\end{align*}
Here $\log_+x=\max(0,\log x)$ and we use zero for the product
at $W_i=0$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:scales}]
It remains to prove
\begin{equation}\label{eq:scaleproj}
          \sum_{i,\pm}\int_0^{\lambda_0}U(Z_i^\pm)
                            \frac{d\lambda}{\lambda}\le CV .
\end{equation}
We can assume $d\ge3/4$. For any unit vector $a$,
$\E(a\cdot X)^4\le C$ by expanding the fourth power on the
cube and dividing by $d$. In particular
$\sum_j|\E[H X_j]|^2\le C\E H^2$ by duality. Thus
$U(Z_i^\pm)\le C\lambda^2$ and the integral for
$\lambda<\sqrt{v_i}$ costs at most $Cv_i$. For the rest, at
each scale consider only $i$ such that $0<\sqrt{v_i}\le\lambda$.
Indices with $v_i=0$ contribute zero throughout.
Use $q_i(\lambda)\le v_i/\lambda^2$.

The squared means of $Z_i^\pm$ are at most $2v_i q_i(\lambda)$
by centering of $F_i^\pm$ and Cauchy--Schwarz on $L_i^c$,
so their integrals cost at most $C v_i$. By symmetry under
simultaneous reflection, $B_i$ is even and $C_i$ is odd.
Hence the linear coefficients come only from $C_i\mathbf1_{L_i}$
up to sign. The coefficient at $X_i$ itself satisfies
\[
          \E[X_i C_i\mathbf1_{L_i}]
              =\E[C_i^2\mathbf1_{L_i}]\le v_i .
\]
Its square integrates to at most $C v_i$ since
$v_i^2\log_+(\lambda_0/\sqrt{v_i})\le C v_i$.

For the off-diagonal terms restrict coordinate $i$ to a band
around its mean half-length. Put
\[
 T_i=X_i\mathbf1_{\{m_i-2\lambda\le |X_i|\le m_i+2\lambda\}},
 \qquad A_i=\E[T_i\mid X_{\hat i}],\qquad
 R_i=C_i\mathbf1_{L_i}-A_i .
\]
Under uniform cube measure the functions $T_i$ are centered and
orthogonal, and their second moments are at most $4\lambda$.
Conditioning on $K$ costs a factor at most $1/d$ in the second
moment of any linear combination. Thus by duality,
\[
                 \sum_i|\E[T_i H]|^2\le C\lambda\E H^2 .
\]

We have $m_i\ge d$, since the base density relative to the
uniform base cube is $B_i/d$ and the integral of $B_i$ there
is $d$, extending by zero off the projection.
On $L_i$ the section contains $[-m_i+2\lambda,m_i-2\lambda]$
and lies in $[-m_i-2\lambda,m_i+2\lambda]$. Thus $A_i=C_i$
on $L_i$. For $B_i\ge1/2$ we have $|A_i|\le2|C_i|$ by
comparing to the centered interval of equal length. Indeed the
symmetric difference has length at most $2|C_i|$, and the
integrand is odd and bounded by one. For $B_i<1/2$ use
$|A_i|\le1\le4|B_i-m_i|$. Hence $R_i$ vanishes on $L_i$ and
$\E R_i^2\le C v_i$.

For $j\ne i$, conditioning first on $X_{\hat i}$ and then on
$X_{\hat j}$ gives
\[
          \E[C_i\mathbf1_{L_i} X_j]=\E[R_i X_j]+\E[T_i C_j].
\]
For the first term,
\[
   \sum_j|\E[R_i X_j]|^2
      \le \E[R_i^2]\sup_{|a|=1}\E[\mathbf1_{L_i^c}(a\cdot X)^2]
      \le C v_i\sqrt{q_i(\lambda)}
\]
by the fourth moment bound. Integrating for $\lambda\ge\sqrt{v_i}$
costs at most $C v_i$. For the other term sum over $i$ first,
getting
\[
          \sum_{i,j}|\E[T_i C_j]|^2
              \le C\lambda\sum_j\E C_j^2\le C\lambda V .
\]
This is integrable against $d\lambda/\lambda$ and proves
\eqref{eq:scaleproj}. Combining with \eqref{eq:truncation} and
the preceding integrals proves \eqref{eq:scales}.
\end{proof}

\section{Two separate logarithmic gains}\label{sec:gains}

\begin{theorem}\label{thm:gains}
Let $K=-K\subseteq Q$ be a convex body. For absolute constants
$c_0,c,C>0$,
\[
 p\le c_0\quad\Longrightarrow\quad
       \min(A_*(K),B_*(K))\ge c\mathcal L-C V .
\]
In particular, for some absolute $\eta,\epsilon>0$, if
$p\le\epsilon$ and
\[
\sum_i\E[W_i\mathbf1_{\{B_i<1-\eta\}}]\le\epsilon V,
\]
then $A_*(K),B_*(K)\ge V$. In this case both are positive
unless $K$ is a coordinate box.
\end{theorem}

\subsection*{Two scalar costs}
We adapt the interval calculation of \cite[Section~10]{Goel2026RI}.
Here the centers can move, and we keep the two gains separate.
Fix a coordinate $i$ and write $w=s_{\hat i}$, $m=m_i$,
$b=B_i(X)/m$, $a=C_i(X)/m$ and $b',a'$ for the copies from $Y$.
Take $d\ge3/4$. Recall $1\ge m\ge d$ by the base density $B_i/d$
relative to uniform measure on the base cube. Thus $0<b\le2$
almost surely and $\E b=1$. With $\phi(x)=x-1-\log x$,
\begin{equation}\label{eq:shortcost}
              \E\phi(b^2)\le C\Var b .
\end{equation}
For $b\ge1/2$ use the pointwise quadratic bound at one.
For shorter lengths, use the uniform probability on the projection
of $K$ onto the base and write $U(x)$ for its distribution
function of $B_i/m$. Then $U(1/2)\le2p/d$ by integrating $1-B_i$
on the base cube. By concavity of $B_i$ and Brunn--Minkowski,
$1-U$ is log-concave and starts at one. Hence for $0<x\le1/2$
and small $p$,
\[
           U(x)\le -2x\log(1-U(1/2))\le3x U(1/2).
\]
Thus $[1/4,1/2]$ has mass at least $U(1/2)/4$. The density of the
actual base law relative to this projection law is $b$ divided by
its projection mean. This mean lies between $d$ and $1/d$.
Consequently $\Var b\ge cU(1/2)$, while $b\phi(b^2)$ is bounded
for $0<b<1/2$. This proves \eqref{eq:shortcost}.

Given the two bases, $u=s_i/m$ has density $f$ and, given also
$u$, $t_i/m$ is uniform on an interval of half-length $\ell$, where
\[
 \ell=\max\{0,\min(b,b',(b+b')/2-|u-(a+a')/2|)\},\qquad
 f=\ell/(bb').
\]
This follows by intersecting intervals with Jacobian two.
Write $l=\min(b,b')$, $h_0=\max(b,b')$ and $q_0=l/h_0$.
The density has a plateau of height $1/h_0$ and two linear ramps
of combined mass $q_0$. Direct integration gives
\[
  -2\int f\log f\,du=2\log h_0+q_0,\qquad
  \int f\log\ell^2\,du=2\log l-q_0 .
\]
Write $\E_w$ for the conditional average over the bases given $w$.
Let $F=\E_w f$ and $P=\E_w[f\ell^2]/F$ where $F>0$. Put
\[
 I_i=2\E\int(f\log(f/F)-f+F)\,du,\qquad
 J_i=\E\int f\phi(\ell^2/P)\,du .
\]
Terms multiplied by $f=0$ are zero, leaving $2F$ in the first
integrand. Where $F=0$ use zero for both integrands almost surely.
The entropy terms are finite by the bounded supports, the bound
$f\le1/h_0$ and \eqref{eq:shortcost}. Indeed the negative log
part integrates against $f$ on bounded support, and $F$ is the
conditional density for a coordinate of a vector having bounded
joint and marginal densities with compact support. The formula for
$\int f\log\ell^2$ and Jensen give integrability of $\log P$
under the sampled law.

By the chain rule $h(s)\ge\sum_i h(s_i\mid s_{\hat i})$.
Given $w,u$ the posterior law on the bases is weighted by $f/F$.
Thus the mean conditional variance of $t_i$ given $s$ and the
other differences, averaged at fixed $s$, is $m^2 P/3$.
This bounds below the residual variance after optimal linear
prediction from any preceding coordinates of $t$ at fixed $s$.
Use successive Schur complements, and Hadamard for the original
covariance with diagonal entries $m^2 D_i/3$,
$D_i=\E(b^2+3a^2)$. By \eqref{eq:astar} and \eqref{eq:bstar},
\begin{align*}
 A_*&\ge\sum_i\left(I_i+\E[2\log h_0+q_0-1]-\log D_i\right),\\
 B_*&\ge\sum_i\left(J_i+\E[2\log l-q_0+1]-\log D_i\right).
\end{align*}
Indeed the affine corrections vanish on averaging given $w$,
and $\E\int F\log P\,du=J_i+\E\int f\log\ell^2\,du$.
Both sums outside the gains cost at most $CV$ in absolute value.
The bracketed terms are $\log b+\log b'\pm\phi(q_0)$.
We have $0\le\log D_i\le C v_i$ and $|\E\log b|\le C v_i$
by \eqref{eq:shortcost}. Also
$\phi(q_0)\le C(\phi(b^2)+\phi((b')^2))$ by Taylor when
$l\ge1/2$ and by $h_0\le2$ and logarithmic growth otherwise.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:gains}]
Use the two edges $u=\pm(1-16\lambda)$ for $0<\lambda\le1/64$
and put $r=16\lambda$. On $N_i(\lambda)$ the shifts have magnitude
at most $2\lambda$ and the lengths $b,b'$ differ from one by
at most $2\lambda$. Thus the sloping part applies and
\[
     \ell=r+\frac{F_i^\pm(X)+F_i^\pm(Y)}{2m}
                     \in[3r/4,5r/4],\qquad f\asymp r .
\]
For each $w$ restrict the two nonnegative integrands to $N_i$.
Minimize the conditional average of the second over positive $P$.
When the event has positive conditional probability the minimizer
is the $f$-weighted mean of $\ell^2$ there. The quadratic bound
from below on $\phi$ over the resulting compact positive range of
$\ell^2/P$ gives a lower bound
\[
 c r^{-3}\Pr(N_i\mid w)\Var(\ell^2\mid w,N_i)
      \ge c' r^{-1}\Pr(N_i\mid w)\Var(\ell\mid w,N_i).
\]
For the first integrand minimize over positive $F$, giving the
conditional mean of $f$ on $N_i$. Since $f\asymp r$, the second
derivative of $f\log f$ gives a lower bound
$c r^{-1}\Pr(N_i\mid w)\Var(f\mid w,N_i)$.
But on this event
\[
    |f-\ell|\le C r(|b-1|+|b'-1|).
\]
Thus this last variance is at least half the variance of $\ell$
minus $C r^2\E_w[W_i(X)+W_i(Y)\mid N_i]$, by the triangle
inequality in centered $L^2$. After weighting by the probability,
dividing by $r$, averaging and integrating over the edges,
the error costs at most $C v_i$.

In both estimates the remaining term at either edge after averaging
is at least $c D_i^\pm(\lambda)/r$, since the variance of $\ell$
has the factor $1/(4m^2)$. Integrate with
$|du|/r=d\lambda/\lambda$ and use Theorem~\ref{thm:scales}.
This gives $\sum I_i,\sum J_i\ge c\mathcal L-CV$ separately
and proves the first assertion. On $B_i\ge1-\eta$ we have
$W_i\le 2\eta^2$ for $p\le\eta$, since $|C_i|\le1-B_i$.
Everywhere $W_i\le2$. Thus the second assertion follows by
choosing $\eta$ small, then $\epsilon$ sufficiently small.
If $V=0$ the conditional coordinate laws are fixed centered
uniforms, giving a product and hence a box by closedness.
\end{proof}

\section{The entropy comparison fails on cross-polytopes}\label{sec:cross}

\begin{proposition}\label{prop:cross}
Let $K_n=\{x\in\R^n:\sum_i|x_i|\le n\}$. Then
\[
 \lim_{n\to\infty}\frac{A_*(K_n)}n
      =1+\log(2/3)-\int_0^\infty\frac{e^{-u}}{1+u}\,du<0,\qquad
 \liminf_{n\to\infty}\frac{\mathcal D(K_n)}n>0 .
\]
\end{proposition}
\begin{proof}
The first marginal has density $(1-|x|/n)_+^{n-1}/2$ and tends
to the standard Laplace density $e^{-|x|}/2$. We have
$\Sigma=\sigma_n^2 I$, $\sigma_n^2=2n^2/((n+1)(n+2))\to2$.
Let $Z$ be the mean of two independent standard Laplace variables,
of density $g(z)=(1+2|z|)e^{-2|z|}/2$ by convolution.
We have
\[
 \frac{h(S)}n\longrightarrow h(Z)=\log 2+1-\tfrac12 I_0,\qquad
 I_0=\int_0^\infty e^{-u}/(1+u)\,du .
\]
Indeed the relative entropy of $U_{K_n}$ with respect to the
product Laplace law is
\[
      n\log2+\frac{n^2}{n+1}-\log(2^n n^n/n!)=O(\log n)
\]
by radial integration and Stirling's formula. Thus the midpoint
law has relative entropy $O(\log n)$ with respect to $g^{\otimes n}$
by applying data processing to two independent copies.
Its cross entropy per coordinate tends to $h(Z)$ by marginal
convergence, bounded second moments and the at most linear growth
of $|\log g|$. Rescaling the midpoint to $S$ adds $o(1)$ per
coordinate. For the formula for $h(Z)$ integrate by parts using
the density $(1+u)e^{-u}/2$ of $2|Z|$ on $u>0$.

To see strict negativity, put
$P(u)=\sum_{j=0}^8\binom8j(-u)^j/j!$ and $R=P(-1)$.
Since $P(u)e^{-u}=(d/du)^8(u^8 e^{-u})/8!$, $P$ is orthogonal
to polynomials of degree below eight under exponential weight.
In particular it is orthogonal to $(1-P/R)/(1+u)$. Thus
\begin{align*}
 I_0&\ge \int_0^\infty\frac{1-P(u)^2/R^2}{1+u}e^{-u}\,du
      =\int_0^\infty\frac{1-P(u)/R}{1+u}e^{-u}\,du\\
    &=\frac1R\sum_{j=1}^8\frac{\binom8j}{j!}
                   \sum_{k=0}^{j-1}(-1)^k k!>.595 .
\end{align*}
The numerator exceeds $21.31$ and $R<35.76$ by direct summation.
Since $\log(3/2)\ge2(1/5+1/375)>.405$, the first claim follows.
Meanwhile $G(K_n)/n\to 2-\log6$. For any convex body in dimension
$n$, $G/n\le\log(2\pi\mathrm e/12)$ by the Gaussian entropy bound.
Hence $\liminf\mathcal D(K_n)/n\ge
2(2-\log6)-\log(2\pi\mathrm e/12)>0$.
\end{proof}

\section{Long sections with a shared random width}\label{sec:blocks}

The small-loss assumption in Theorem~\ref{thm:gains} matters.
In the example below each block of coordinates shares a random
width. Its variation contributes to $\mathcal L$ in every coordinate,
but the midpoint already estimates the average of the two sampled
widths accurately.

\begin{theorem}\label{thm:blocks}
Fix $0<\delta<1/8$. In dimension $2m$ let
\[
 K_m=\{(x,y)\in\R^m\times\R^m:
  \max(\|x\|_\infty,\|y\|_\infty)\le1+\delta,\quad
                    \|x\|_\infty+\|y\|_\infty\le2\}.
\]
Evaluate $V,\mathcal L$ on $K_m/(1+\delta)$, an unconditional body
in the cube $[-1,1]^{2m}$ whose nonempty coordinate sections have half-length
at least $(1-\delta)/(1+\delta)$. As $m\to\infty$,
\[
\begin{gathered}
 V\asymp 1,\qquad \mathcal L\asymp\log m,\qquad
 \mathcal D(K_m)=2\log\log m+O(1),\\
 A_*(K_m)=\log\log m+O(1),\qquad B_*(K_m)=\log\log m+O(1).
\end{gathered}
\]
Here $a\asymp b$ denotes two-sided comparability up to positive
constants, and constants may depend on $\delta$.
\end{theorem}

Thus even for arbitrarily long sections a lower bound
$c\mathcal L-CV$ with $c>0$ cannot hold at arbitrary total loss
for either term or their sum. The random intersection comparison
itself holds strictly on this family for large $m$.

\subsection*{The two radii}

We work with the unscaled body. Conditional on the second block
of $X$, the first block is uniform in a cube of radius
$b=\min(1+\delta,2-\|X_{\rm second}\|_\infty)$. This is also the
conditional half-length of each first-block coordinate given
all other coordinates. By radial integration in the second block
the unnormalized law of $b$ has density $b^m(2-b)^{m-1}$ on
$[1-\delta,1+\delta)$ and an atom of mass $(1-\delta^2)^m/m$ at
$1+\delta$. Its total mass is comparable to $\tau=m^{-1/2}$,
since the density equals $b(1-(b-1)^2)^{m-1}$. In particular
the volume of $K_m$ is of order $2^{2m}\sqrt m$, so its fraction
of the outer cube tends to zero. We have
\[
  \Pr(|b-1|>z)\le C e^{-cmz^2}\quad(z\ge0),\qquad
  \E b=1+O(1/m),\qquad \Var b\asymp1/m.
\]
For the mean, in the integral of $b-1$ only the odd part of the
density about one contributes, apart from the atom. For the
variance, both intervals $\tau\le\pm(b-1)\le2\tau$ have mass
bounded below for large $m$. This proves the claims on $V$ and
$\mathcal L$ by symmetry of the two blocks, using those intervals
for the lower bound and Jensen for $x\log(\mathrm e/x)$ for the
upper bound.

Let $b'$ be the corresponding radius from $Y$ and set
\[
                  R=(b+b')/2,\qquad H=(b-b')/2.
\]
Given the radii, the first block of $s$ has independent
coordinates with common density
\[
       f(u)=\ell(u)/(bb'),\qquad
       \ell(u)=(R-\max(|u|,|H|))_+ .
\]
Given also this block of $s$, the first-block coordinates of $t$
are independent uniforms with half-lengths $\ell(s_i)$ and centers
$\operatorname{sign}(s_i H)\min(|s_i|,|H|)$. This follows by
intersecting intervals and holds also when conditioning on the
two original second blocks in place of the radii.

Put $h_0=\max(b,b')$, $l=\min(b,b')$, $q=l/h_0$. The interval
formulas in Section~\ref{sec:gains} give $2h(f)=2\log h_0+q$ and
$\int f\log\ell^2=2\log l-q$, with $h(f)$ the entropy of the
density $f$. Since $\E\log b=O(1/m)$ and $q-1-\log q=O(H^2)$,
\begin{equation}\label{eq:blockscalar}
       2\E h(f)=1+O(1/m),\qquad
       \E\int f\log\ell^2=-1+O(1/m).
\end{equation}
The covariance of $X$ is $(\E b^2)I/3$ by symmetry, so
\begin{equation}\label{eq:blockab}
 \begin{aligned}
   A_*&=2h(s)-2m+O(1),\\
   B_*&=2m+\E\log\det(3\Cov(t\mid s))+O(1).
 \end{aligned}
\end{equation}

\subsection*{Estimating the average radius}

Using any $m-1$ of the first-block midpoint coordinates, we
construct an estimator $\widehat R$ valued in $[1-\delta,1+\delta]$
such that
\begin{equation}\label{eq:blockestimate}
        \E|\widehat R-R|^2\le C\tau^2/\log m,\qquad
        \E|\widehat R-R|^4\le C\tau^4 .
\end{equation}
For large $m$, put $L=\log(m^{1/4}/2)$ and take
$\psi(u)=1/(1-|u|)$ for $1/2\le |u|\le1-m^{-1/4}$,
zero elsewhere. With $\bar\psi$ its sample mean over the chosen
coordinates, project
\[
        1+\frac{\bar\psi-2(1/2-m^{-1/4})}{2L}
\]
onto the indicated interval. On $|R-1|\le m^{-1/4}/2$ the conditional
mean of $\bar\psi$ given $b,b'$ is exactly
\[
          \frac{2}{bb'}\big(1/2-m^{-1/4}+(R-1)L\big)
\]
by integration on the sloping parts of $f$. Thus the conditional
bias before projection has magnitude at most
$C(|b-1|+|b'-1|)(L^{-1}+|R-1|)$. Its second and fourth powers
integrate on this event to $O(\tau^2/L^2)$ and $O(\tau^4)$,
respectively, by the tail estimate for the radii.
The conditional second and fourth moments of one $\psi$ are
at most $CL$ and $C\sqrt m$ since $f(u)\le C(1-|u|)$ on the
integration range. Hence the centered sample mean has conditional
variance at most $CL/m$ and fourth moment at most
$C(L^2/m^2+\sqrt m/m^3)$ by expanding and using independence.
This gives \eqref{eq:blockestimate}, since the complementary event
has exponentially small probability in $\sqrt m$ and projection
bounds the error there.

\subsection*{The entropy of the midpoint}

Write $S_1,S_2$ for the two blocks of $s$ and $I$ for mutual
information. Then
\[
                    h(S_1)=m\E h(f)+I(S_1;(b,b')) .
\]
To bound the information below, condition on the event $E$ that
both radii are in their continuous parts. Its probability is
$1-O(e^{-cm})$. The conditional density of $R$ is bounded by
$C/\tau$ by convolution, so $h(R\mid E)\ge\log\tau-C$. Also
\[
       h(R\mid S_1,E)
       \le\tfrac12\log\big(2\pi\mathrm e\,\E[|\widehat R-R|^2\mid E]\big)
       \le\log\tau-\tfrac12\log\log m+C
\]
by the Gaussian entropy bound and \eqref{eq:blockestimate}.
As $E$ is determined by the radii, the information chain rule gives
\[
 I(S_1;(b,b'))\ge\Pr(E)I(S_1;R\mid E)\ge\tfrac12\log\log m-C .
\]

For the upper bound let $\alpha=\tau/\sqrt{\log m}$ and round $R$
upwards on a mesh of spacing $\alpha$ to get $R'$. The discrete
entropy of $R'$ is at most $\tfrac12\log\log m+C$. Indeed adding
independent uniform noise on $[0,1]$ to the integer mesh index gives
this entropy as a differential entropy, with variance $O(\log m)$.
On each mesh cell take the product reference law with common
density $g(u)=(R'-|u|)_+/(R')^2$. Then
\[
     D_{\rm KL}(f\Vert g)
             \le\int_{\{g>0\}}(f-g)^2/g
             \le C\big(\alpha^2\log(\mathrm e/\alpha)+H^2\big).
\]
Indeed replacing $1/(bb')$ by $1/(R')^2$ in $f$ costs
$O((\alpha+H^2)^2)$ in the squared norm since
$bb'=R^2-H^2$ and $\ell\le R'-|u|$ on the support.
Replacing the plateau by the ramp costs $O(|H|^3)$ near zero.
The difference of the two triangular numerators on $|u|\le R'$
is at most $\min(\alpha,R'-|u|)$, giving the logarithm by
integration. Averaging and multiplying by $m$ costs $O(1)$.
By the relative entropy chain rule this bounds
$I(S_1;(b,b')\mid R')$, so
\[
                   I(S_1;(b,b'))=\tfrac12\log\log m+O(1).
\]
The second block estimates essentially the same parameter.
Let $R_2$ be its analogue of $R$. Given the original second
block of $X$, the first block has maximum absolute coordinate
$bU$ with $\Pr(U\le z)=z^m$ on $[0,1]$. Its mean squared
distance from $b$ is therefore at most $C/m^2$.
The radius of the second block given the first is
$\min(1+\delta,2-bU)$, differing from $2-b$ by at most
$b(1-U)$ since $2-b\le1+\delta$. Applying this also to $Y$ gives
$\E(R+R_2-2)^2\le C/m^2$.

Write $N$ for the integer mesh index of $R'$. On $E$ each index
has conditional probability at most $C\alpha/\tau$, so its
discrete entropy satisfies $H(N)\ge\tfrac12\log\log m-C$ by
conditioning on the indicator of $E$. Both blocks separately
estimate $R$ to mean squared error $O(\alpha^2)$ by
\eqref{eq:blockestimate}, using two minus the estimator of
$R_2$ for the second. Rounding these estimates to mesh indices
gives errors of bounded second moment. The same uniform noise
argument applied to these integer errors shows $H(N\mid S_j)\le C$
for $j=1,2$. By the chain rule,
\[
 I(S_1;S_2)\ge H(N)-H(N\mid S_1)-H(N\mid S_2)
                       \ge\tfrac12\log\log m-C.
\]
Thus $h(s)=2h(S_1)-I(S_1;S_2)$ gives the desired upper bound.
For the lower bound $h(s)\ge h(S_1)+m\E h(f)$ by conditioning
the second block on the two original first blocks.
Equations \eqref{eq:blockscalar} and \eqref{eq:blockab} give
\begin{equation}\label{eq:blockentropy}
                  A_*=\log\log m+O(1).
\end{equation}

\subsection*{The conditional covariance}

Write $H_1=H$ and let $H_2$ be the corresponding half-difference
of the second-block radii. The same estimate on $bU$ used for
$R+R_2$ gives
\begin{equation}\label{eq:sharedshift}
                         \E(H_1+H_2)^2\le C/m^2 .
\end{equation}
In formulas over both blocks, $\ell_i$ is $\ell(s_i)$ using the
radii for the block containing $i$. Set
\[
 P=3\Cov(t\mid s),\qquad d_i=\E[\ell_i^2\mid s],\qquad
 D=\operatorname{diag}(d_i),\qquad P_0=D^{-1/2}P D^{-1/2}.
\]
These matrices are positive definite almost surely. Each diagonal
entry of $P^{-1}$ is at most $1/d_i$. Indeed, put $i$ last in
the Schur complement calculation. Its residual variance after
linear prediction, multiplied by three, is at least $d_i$ by
conditioning on all other differences, since these and $s$ fix
the opposite blocks of $X,Y$. Therefore $\tr P_0^{-1}\le2m$.
If $\Lambda$ is the largest eigenvalue of $P_0$, then
$\Lambda\ge1$ and
\[
               \log\det P\ge \sum_i\log d_i+\log\Lambda-1 .
\]
Here we used $\log x\ge1-1/x$ on the other $2m-1$ eigenvalues.
The expectation of the sum is at least $-2m-O(1)$ by Jensen
and \eqref{eq:blockscalar}.

\paragraph{Detecting the common shift.}
With $\psi,L$ from the estimation of $R$ put
\[
   a_i=\frac{\operatorname{sign}(s_i)\psi(s_i)^2}{2mL}
\]
on the first block and zero on the second. We claim
\begin{equation}\label{eq:shifterror}
         \E\big[(a^\top t-H)^2+a^\top D a\big]\le C/(m\log m).
\end{equation}
Given $b,b'$ and the single block $S_1$, the first-block coordinates
of $t$ are independent intervals, so the conditional mean of $a^\top t$
is $H\sum_i|a_i|$ since $|s_i|\ge1/2>|H|$ on the support of the weights,
and its conditional variance is $\sum_i a_i^2\ell_i^2/3$. Because $a$
depends only on $S_1$ while $d_i=\E[\ell_i^2\mid s]$ conditions on the
full midpoint $s$, the tower property implies that the expectation of
$\sum_i a_i^2\ell_i^2$ equals $\E a^\top D a$.

On $|R-1|\le m^{-1/4}/2$, the conditional mean of $\sum_i|a_i|$
given $b,b'$ is
\[
            \frac1{bb'}\left(1+\frac{(R-1)(m^{1/4}-2)}L\right)
\]
by integration against $f$. The conditional variance is at most
$C\sqrt m/(mL^2)$ by the fourth moment estimate for $\psi$.
Consequently the contribution of
$H^2(\sum_i|a_i|-1)^2$ to the expectation is $O(1/(mL))$,
using $\E H^2=O(1/m)$ and fourth moments of order $O(m^{-2})$
for $H,b-1,b'-1$. Also on this event
$\ell_i\le C(1-|s_i|)$ on the support of $a_i$, so
$\psi(s_i)^4\ell_i^2\le C\psi(s_i)^2$. The second moment bound
for $\psi$ therefore gives $O(1/(mL))$ for the variance term.
On the complementary event all quantities grow at most polynomially
in $m$, while its probability decays exponentially in $\sqrt m$.
This proves \eqref{eq:shifterror}.

Put $q_m=m\log m$. By exchange $\E[t\mid s]=0$, so
$\E[(a^\top t)^2\mid s]=a^\top P a/3\le\Lambda a^\top D a/3$.
Hence
\[
  1+q_m\E[H^2\mid s]\le
   \Lambda\left(1+2q_m\big(\E[(a^\top t-H)^2\mid s]+a^\top D a\big)\right).
\]
Take logarithms and expectations. By Jensen in opposite directions
on the two sides and \eqref{eq:shifterror},
\[
      \E\log\Lambda\ge\E\log(1+q_m H^2)-C\ge\log\log m-C .
\]
Indeed on the event $E$ that both radii are continuous draws,
$H/\tau$ has a bounded conditional density by convolution. The
negative part of $\log((H/\tau)^2)$ thus has bounded conditional
expectation. Use $\Pr(E)=1-O(e^{-cm})$ and the nonnegative
regularized logarithm on the complement. This proves the lower
bound $B_*\ge\log\log m-C$ by \eqref{eq:blockab}.

\paragraph{One rank-one correction.}
In each block let $\widehat R_i$ estimate its own average radius
using the other observations of that block. Put
\[
   w_i=\max(\tau,\widehat R_i-|s_i|),\qquad z_i=\operatorname{sign}(s_i).
\]
With $\phi(x)=x-1-\log x$ we have
\begin{equation}\label{eq:blockerror}
 \E w_i^{-2}\le C\log m,\qquad
 \E\phi(\ell_i^2/w_i^2)\le C/m .
\end{equation}
To check this in the first block, condition on both radii and the
other midpoint coordinates in this block, so $s_i$ has density
$f$. Put $e_i=|\widehat R_i-R|$, $b_0=\tau+e_i$ and $v=R-|s_i|$.
On $|s_i|\le |H|$ both $\ell_i,w_i$ are bounded above and away
from zero, with difference at most $e_i+|H|$. Thus the conditional
integral for $\phi$ there costs at most $C(e_i^2+H^2)$. On the
ramps $\ell_i=v$ and the density is at most $Cv$. For $v>2b_0$
the quantities are comparable with difference at most $e_i$,
giving costs $C\log(\mathrm e/\tau)$ for the reciprocal square
and $Ce_i^2\log(\mathrm e/\tau)$ for the second estimate by
Taylor's inequality. For $v\le2b_0$ use $\tau\le w_i\le3b_0$.
The respective costs are at most $Cb_0^2/\tau^2$ and
\[
     C\int_0^{2b_0} v\big(1+b_0^2/\tau^2+\log(3b_0/v)\big)\,dv
                     \le C b_0^4/\tau^2 .
\]
Now \eqref{eq:blockestimate} and symmetry give \eqref{eq:blockerror}.

Let $z'_i=z_i$ on the first block and $z'_i=-z_i$ on the second.
Use $M=\operatorname{diag}(w_i^2)+\tau^2 z'(z')^\top$.
The tangent inequality for the log determinant, the matrix
determinant lemma and \eqref{eq:blockerror} give
\begin{align*}
 \E\log\det P&\le\E\log\det M+3\E[t^\top M^{-1}t]-2m,\\
 \E\log\det M&\le\sum_i\E\log w_i^2+
               \log\left(1+\tau^2\sum_i\E w_i^{-2}\right)\\
             &\le\sum_i\E\log w_i^2+\log\log m+C .
\end{align*}
Here $M$ is measurable in the full midpoint $s$, and the first display
uses the conditional trace identity
$\E[\tr(P M^{-1})]=3\E[t^\top M^{-1}t]$. Completing the square gives
\[
 t^\top M^{-1}t
       =\min_h\left\{h^2/\tau^2+\sum_i(t_i-hz'_i)^2/w_i^2\right\}.
\]
Because this minimization holds pointwise after applying the trace
identity, we may test with the random first shift $h=H_1$. The first term has bounded expectation. In the
second block we may replace $-H_1$ by $H_2$ in the residuals
at a total expected cost $O(1)$, as we now verify.

For block $j$ put $r_i=t_i-H_j z_i$ on that block. Given its
radii and its own midpoint, the $r_i$ are independent with
variance $\ell_i^2/3$ and means bounded in magnitude by
$|H_j|\mathbf1_{\{|s_i|<|H_j|\}}$. There $w_i\ge1-2\delta$.
It follows that
\[
  3\sum_i\E[r_i^2/w_i^2]\le\sum_i\E[\ell_i^2/w_i^2]+C,\qquad
  \E\left(\sum_{i\ {\rm in\ block\ }2} z_i r_i/w_i^2\right)^2\le C m^2.
\]
In the second estimate the means contribute at most $Cm^2\E H_2^2$.
The contribution of the variances is at most
\[
   m\sum_i\E[\ell_i^2/w_i^2]\le Cm^2
\]
by $w_i^{-2}\le m$, \eqref{eq:blockerror} and $x\le C(1+\phi(x))$.
Expanding the second-block squares, the cross term is therefore
$O(1)$ in expectation by \eqref{eq:sharedshift} and Cauchy--Schwarz.
The squared shift costs at most $m^2\E(H_1+H_2)^2=O(1)$ as well.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:blocks}]
Combining the estimates gives
\begin{align*}
 \E\log\det P
   &\le\sum_i\E\left[\log\ell_i^2+\phi(\ell_i^2/w_i^2)\right]
                              +\log\log m+C\\
   &\le -2m+\log\log m+C
\end{align*}
by \eqref{eq:blockscalar} and \eqref{eq:blockerror}.
Together with the lower bound this gives $B_*=\log\log m+O(1)$
by \eqref{eq:blockab}. Equation~\eqref{eq:blockentropy} now yields
$\mathcal D(K_m)=2\log\log m+O(1)$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}